\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm}
\usepackage[margin=28mm,top=26mm,bottom=27mm,headheight=14pt]{geometry}
\usepackage{microtype,xcolor,fancyhdr}
\definecolor{ink}{HTML}{173C56}
\definecolor{link}{HTML}{126276}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=link,urlcolor=link]{hyperref}
\hypersetup{pdftitle={Exact and asymptotic quotients of exponential Abel coordinates},pdfauthor={Etsuo Kato}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}
\newtheorem{remark}[theorem]{Remark}
\begin{document}
\thispagestyle{plain}
\begin{center}
{\LARGE\bfseries\color{ink}Exact and asymptotic quotients\\[4pt]of exponential Abel coordinates\par}
\medskip
{\large Etsuo Kato}\par
\smallskip 4 January 2027
\end{center}
\begin{abstract}
For two distinct exponential bases above the fixed-point threshold, an exact comparison of Abel heights on a tail collapses the entire target quotient as soon as the source quotient identifies a nonzero increment. For continuous increasing Abel coordinates, we characterize all limiting periodic displacements attainable with a fixed target. The integer orbit fixes $P(0)$, and a continuous one-periodic profile with that value occurs exactly when $t\mapsto t+P(t)$ is strictly increasing. We compute the optimal target shift and the uniform additive error on each subgroup. For each admissible least period $p=1/m$, the smallest positive subgroup error is attained on a subgroup whose image modulo $p$ has prime order. As the source varies, this error ranges over $(0,p/2)$. At fixed oscillation $r$ its range is $(0,r]$ for $0<r<p/2$ and $(r-p/2,p/2)$ for $p/2\le r<p$. Every value in either interval can be realized with a minimizing subgroup of order two modulo $p$.
\end{abstract}
\noindent\textbf{MSC 2020.} 39B12, 26A18.

\noindent\textbf{Keywords.} Abel equation, change of base, periodic displacement, additive subgroups, uniform approximation.

\section{Two ways of comparing differences}\label{sec:1}
Write $\eta=e^{1/e}$ and $E_b(x)=b^x$. For $b>\eta$ let $A_b$ be an increasing homeomorphism from $[1,\infty)$ onto $[0,\infty)$ with
\[
A_b(E_b(x))=A_b(x)+1.
\]
Write $T_b=A_b^{-1}$. In particular $A_b(1)=0$. Since $E_b(x)>x$ for $x\ge1$, its iterates at 1 increase to infinity. Any increasing homeomorphism $[1,b]\to[0,1]$ extends uniquely by the equation above. Nonnegative integer superscripts on maps denote iterates. We do not assume differentiability. For two such choices write
\[
F=A_c\circ T_b,\qquad G(t)=F(t)-t.
\]
A subgroup $N\leq(\mathbb R,+)$ gives the equivalence $x\sim y$ if $A_b(x)-A_b(y)\in N$. An exact comparison with a second subgroup $M$ asks that this implication hold on a tail:
\begin{equation}\label{eq:1}
s-t\in N\quad\Longrightarrow\quad F(s)-F(t)\in M.
\end{equation}
Equivalently, for some $R\ge0$, the rule $t+N\mapsto F(t)+M$ is well defined on the image of $[R,\infty)$ in $\mathbb R/N$, with values in $\mathbb R/M$. The subgroups need not be closed.

A different observation retains an actual real increment. For $h,k\in\mathbb R$ put
\[
\varepsilon(h,k)=\lim_{R\to\infty}\sup_{t\ge R}|F(t+h)-F(t)-k|.
\]
Only sufficiently large $R$ are used. We ask for a single target shift, and then for an additive choice on a subgroup. This convention avoids the degeneracy of distance to a dense subgroup. Section~\ref{sec:4} also treats a uniform tail limit in which both endpoints are restricted.

The obstruction to simultaneous translations follows from the rigidity of Abel differences \cite{Rigidity}. Smooth transitions are studied in \cite{Scales}, while \cite{Congruences} concerns congruences for a partial operation whose outputs can again serve as inputs. The comparison of iterates below has a precedent in Walker's construction \cite{Walker}.

Under Hypotheses~2.2 and 2.4 of \cite{Phase}, Justus proves uniform convergence of logarithmic tails and a mixed-base phase law \cite[Theorems~5.6 and 5.7, Lemma~5.8]{Phase}. Our $P$ corresponds to the full phase $\Phi_{c,b}$ in that notation, including its mean, whereas $P_{c,b}$ in \cite{Phase} denotes the centered phase. Above the threshold, \cite[Remark~2.6 and Appendix~D]{Phase} uses a stopped logarithmic iteration to establish the estimates of Hypotheses~2.2(R2) and 2.4 in the form needed for the phase law. The passage to Abel coordinates in \cite[Theorem~5.7]{Phase} uses local Lipschitz continuity from Hypothesis~2.2(R3). Lemma~\ref{res:3.1} below uses only uniform continuity on compact intervals.

Assuming the phase laws in both directions, Justus \cite[Theorem~A]{Circle} proves that the resulting lifts are mutually inverse increasing homeomorphisms. In our setting Lemma~\ref{res:3.1} supplies both limits. Justus \cite[Corollaries~3.3 and 5.9]{Phase} identifies the integer-height shift with the phase at zero when the diagonal tail exists. Proposition~\ref{res:3.2} shows that this value is the only normalization constraint and proves the converse realization statement.

For the comparison maps in Lemma~\ref{res:3.1}, uniform convergence is already proved in \cite[Proposition~3.1]{ChangeBase} with the bases interchanged. See also \cite[Theorem~A]{ChangeBase} for analytic tetrations, \cite[Theorem~6.6]{ChangeBase} for analytic Abel coordinates of shifted exponentials, and \cite[Lemma~3.1]{Scales} for a smooth version. The positive shifts with zero inclusion error for nonconstant drift are identified in \cite[Lemma~6.1]{ChangeBase}. We give direct proofs to isolate what continuity alone supplies, then study realization and the optimal error on entire subgroups.

\section{Exact collapse}\label{sec:2}
\begin{theorem}\label{res:2.1}
If $b\ne c$ and $h\ne0$, then on every right ray on which both arguments are defined the set of values of $F(t+h)-F(t)$ contains a nondegenerate interval. In particular it generates $\mathbb R$ additively. Thus~\eqref{eq:1} holds if and only if $N=\{0\}$ or $M=\mathbb R$.
\end{theorem}

\begin{proof} We use a weaker form of the uniform comparison of iterates and heights in \cite[\mbox{Lemma~10}]{Rigidity}. Choose $K>1$ with $K\log c>\log b$ and $K\log b>\log c$. For all sufficiently large~$x$,
\[
E_c(Kx)\ge K E_b(x),\qquad E_b(Kx)\ge K E_c(x).
\]
Choose $X$ so that $X/K\ge1$ and both inequalities hold for every argument at least $X/K$. For $x\ge X$ and $n\ge0$ induction gives
\[
K E_c^n(x/K)\le E_b^n(x),\qquad K E_b^n(x)\le E_c^n(Kx).
\]
Both start with equality. To advance the first inequality from $n$ to $n+1$, apply $E_b$ to it and use the comparison at $E_c^n(x/K)$. To advance the second, apply $E_c$ and compare at $E_b^n(x)$. Both arguments remain above the cutoff. Dropping the factors $K$ on the left and applying $A_c$ yields
\[
A_c(x/K)-A_b(x)\le G(A_b(x)+n)\le A_c(Kx)-A_b(x).
\]
As $x$ ranges over $[X,E_b(X)]$, both bounds stay finite and the translated height intervals cover $[A_b(X),\infty)$.

If the increment is constant, reversing a negative shift if necessary gives $F(t+h)=F(t)+k$ on a tail with $h>0$. Iteration and boundedness imply $k=h$. Hence $G$ is $h$-periodic there. For $b>c$,
\[
G(t+1)-G(t)=A_c(b^{T_b(t)})-A_c(c^{T_b(t)})>0.
\]
For $b<c$ the sign reverses. Integration over an $h$-period contradicts either strict sign. Continuity now gives the asserted interval. Differences of points of that interval contain a neighborhood of zero, which generates the line. Apply this to any nonzero $h\in N$ to obtain the last assertion. \end{proof}

The constant-increment obstruction also follows by applying the equality-on-a-tail result \cite[Corollary~12(i)]{Rigidity} to $x\mapsto T_b(A_b(x)+h)$, which would translate both heights. The argument above isolates the weaker ingredients needed here.

\section{Limiting displacement for continuous coordinates}\label{sec:3}
Sections~\ref{sec:3}--\ref{sec:5} allow two independent coordinates for the same base as well. The choice of $K$ and the iterate comparisons in Section~\ref{sec:2} remain valid for $b=c$. In that case $F(t+1)=F(t)+1$, so $G$ already agrees with its periodic extension.

\begin{lemma}\label{res:3.1}
There is a unique continuous one-periodic function $P$ with $G(t)=P(t)+o(1)$.
\end{lemma}

\begin{proof} Put $\ell=\log_c$, $\gamma=\log b/\log c$, and on a sufficiently large ray define
\[
Y_n(x)=\ell^n(E_b^n(x)).
\]
The choice of $K$ in Section~\ref{sec:2} gives $1/K<\gamma<K$. Enlarge $X$ so that $X/K>1$, $\ell'\le1/2$ on $[X/K,\infty)$ and $\gamma u-\log_c K\ge u/K$ for $u\ge X$. We repeat the convergence argument of \cite[Proposition~3.1]{ChangeBase} in the form needed here. For $y=E_b^n(x)$,
\[
Y_{n+1}(x)=\ell^n(\gamma y),\qquad Y_n(x)=\ell^n(y).
\]
After one logarithm the arguments differ by $|\log_c\gamma|$. For either initial argument $y,\gamma y$ the $j$th inverse iterate is at least $E_b^{n-j}(x)/K$ for $0\le j\le n$. Indeed $\ell(E_b(u)/K)=\gamma u-\log_c K\ge u/K$ for $u\ge X$ by the choice of $X$. The intermediate intervals satisfy the same bound by monotonicity. Thus for $n\ge1$ and $x\ge X$,
\[
|Y_{n+1}(x)-Y_n(x)|\le 2^{1-n}|\log_c\gamma|.
\]
The $Y_n$ converge uniformly to a continuous function on this ray. On each compact interval their images lie in a common compact subinterval of $[1,\infty)$, by the comparisons in Section~\ref{sec:2}.

For $u$ in a fixed height interval $[U,U+1]$ with $T_b(U)\ge X$,
\[
G(n+u)=A_c(Y_n(T_b(u)))-u.
\]
The right side converges uniformly. Its limiting endpoint values coincide by shifting $n$ by one. Periodic extension gives the required function, and evaluation along integer translates gives uniqueness. \end{proof}

The geometric estimate for $Y_n$ need not give a geometric rate after applying a merely continuous $A_c$.

\begin{proposition}[Realization]\label{res:3.2}
Fix the bases and the target coordinate $A_c$. There is a number $\alpha$ independent of the source coordinate such that the possible limits are precisely the continuous one-periodic functions $P$ satisfying
\[
P(0)=\alpha,\qquad t\longmapsto t+P(t)\ \text{is strictly increasing}.
\]
Moreover $\operatorname{sgn}\alpha=\operatorname{sgn}(b-c)$, where the sign function takes values $-1,0,1$ on negative, zero and positive arguments, respectively.
\end{proposition}

\begin{proof} We first give the two-sided limit argument of Justus \cite[Theorem~A and Lemma~3.1]{Circle} directly for our coordinates. For an initial source coordinate put $L(t)=t+P(t)$. The maps $F_n(t)=F(t+n)-n$ on $[-n,\infty)$ converge locally uniformly on $\mathbb R$ to $L$. Applying Lemma~\ref{res:3.1} in the reverse direction gives local uniform convergence of $F_n^{-1}(s)=F^{-1}(s+n)-n$ to a continuous map $J$. For each fixed $t$, the points $F_n(t)$ eventually lie in a common compact interval. Passing to the limit in $F_n^{-1}(F_n(t))=t$ gives $J(L(t))=t$. Interchanging the maps gives $L(J(t))=t$. Thus the nondecreasing limit $L$ is an increasing homeomorphism.

The integer-height identity in \cite[Corollaries~3.3 and 5.9]{Phase} can be obtained directly in heights, even when the unshifted logarithmic tail is undefined. Since $T_b(n)=E_b^n(1)$,
\[
P(0)=\lim_{n\to\infty}\big(A_c(E_b^n(1))-n\big)=:\alpha.
\]
The sequence starts at zero and its successive differences have the sign of $b-c$ by the unit-increment identity in Section~\ref{sec:2}. This proves the sign assertion and independence.

We now vary the source coordinate. For a related construction that changes the target to remove the drift in a smooth setting, see \cite[Corollary~5.2]{Scales}. Let $Q$ be continuous and one-periodic with $\mathrm{id}+Q$ strictly increasing. Set
\[
\kappa=\alpha-Q(0),\qquad B(t)=t+Q(t)+\kappa,\qquad
\theta=B^{-1}\circ L.
\]
Boundedness of $Q$ makes $B$ onto. Both $B$ and $L$ commute with translation by one and send zero to $\alpha$. Hence $\theta$ fixes zero and commutes with integer translations. The new coordinate $\theta\circ A_b$ is admissible, and its transition satisfies
\[
(F\circ\theta^{-1})(t+n)-n=F_n(\theta^{-1}(t))\longrightarrow B(t).
\]
This realizes $Q+\kappa$, with $\kappa=0$ whenever $Q(0)=\alpha$. \end{proof}

\begin{remark}\label{res:3.3}
Taking $Q=0$ gives constant drift for every pair of bases. Compare the continuous construction starting from an analytic coordinate in \cite[Remark~4.3]{ChangeBase}. Taking $Q(t)=a\sin(2\pi mt)$ for an integer $m\ge1$ and $0<a\le1/(2\pi m)$ realizes least period $1/m$. Indeed the derivative of $\mathrm{id}+Q$ is nonnegative and vanishes at most at isolated points. The same argument realizes $\alpha-\sin(2\pi t)/(2\pi)$, the profile in \cite[Example~5.1]{Circle} shifted by $\alpha$. These choices do not determine the least period for prescribed Kneser coordinates.
\end{remark}

\begin{corollary}[Varying the target]\label{res:3.4}
For fixed ordered bases, the integer part $k=\lfloor\alpha\rfloor$ and the condition $\alpha\in\mathbb Z$ are independent of both coordinates. The possible values of $P(0)$ form either $\{k\}$ in the integral case or $(k,k+1)$ otherwise.
\end{corollary}

\begin{proof} For any other target $\widetilde A_c$, the map $\psi=\widetilde A_c\circ T_c$ fixes zero and satisfies $\psi(t+1)=\psi(t)+1$ for $t\ge0$. For real $t$ set $\psi(t)=\psi(t+n)-n$ using any integer $n\ge0$ with $t+n\ge0$. The translation identity makes the extension independent of $n$. It maps every $[j,j+1]$ increasingly onto itself for $j\in\mathbb Z$, hence is a homeomorphism of $\mathbb R$ fixing every integer. Conversely every such increasing homeomorphism commuting with unit translation gives a target $\psi\circ A_c$. Since
\[
\widetilde A_c(E_b^n(1))-n=\psi\big(A_c(E_b^n(1))-n\big),
\]
the new value is $\psi(\alpha)$. If $k<\alpha<k+1$, choose an increasing piecewise linear homeomorphism of $[k,k+1]$ fixing its endpoints and sending $\alpha$ to any prescribed interior point. Extend by integer translations. By Proposition~\ref{res:3.2} the new value of $P(0)$ equals $\psi(\alpha)$ for every source coordinate. \end{proof}

\begin{example}[Both alternatives for distinct bases]\label{res:3.5}
Fix $c=2$ and any target coordinate. Then $\alpha(b)$ is continuous on $[2,3]$. To see this without choosing a family of source coordinates, let $\ell_2=\log_2$, $\gamma_b=\log_2 b$ and
\[
Z_n(b)=\ell_2^n(E_b^{n+2}(1)).
\]
For $y=E_b^{n+2}(1)$ we have $Z_{n+1}(b)=\ell_2^n(\gamma_b y)$. Since $b\ge2$, the $j$th logarithm of either $y$ or $\gamma_b y$ is at least $E_b^{n+2-j}(1)\ge4$ for $0\le j\le n$. After the first logarithm the difference is $\log_2\gamma_b<1$, and each remaining logarithm contracts it by a factor at most $1/(4\log 2)<1/2$. Hence
\[
0\le Z_{n+1}(b)-Z_n(b)\le 2^{1-n}\qquad(n\ge1).
\]
The series of increments converges uniformly. Since $Z_1(b)=\gamma_b b^b\le54$ and the bounds sum to 2, all $Z_n$ take values in $[4,56]$. The Abel equation gives
\[
A_2(Z_n(b))-2=A_2(E_b^{n+2}(1))-(n+2)\longrightarrow\alpha(b).
\]
Uniform continuity of $A_2$ on $[4,56]$ makes this convergence uniform. Now $\alpha(2)=0$, while $E_3^2(1)=27>16=E_2^3(1)$ gives $A_2(27)-2>1$. Strict increase along the integer orbit gives $\alpha(3)>1$. Both $1/2$ and $1$ therefore occur at bases strictly between 2 and 3.
\end{example}

\section{Individual shifts and coherent shifts}\label{sec:4}
Write $\operatorname{osc}P=\max P-\min P$ and $\operatorname{Per}(P)=\{h\in\mathbb R:P(u+h)=P(u)\text{ for all }u\}$. For constant $P$ the period group is $\mathbb R$. Write $D_h(u)=P(u+h)-P(u)$ and denote the maximum and minimum of $D_h$ by $D_h^+,D_h^-$.

\begin{theorem}\label{res:4.1}
For every real $h,k$,
\[
\varepsilon(h,k)=\|h-k+D_h\|_\infty,\qquad
\min_k \varepsilon(h,k)=\frac{D_h^+-D_h^-}{2}.
\]
The unique minimizing shift is $h+(D_h^++D_h^-)/2$. Zero error is equivalent to $k=h$ and $h\in\operatorname{Per}(P)$.
\end{theorem}

\begin{proof} The two remainder terms tend uniformly to zero on tails for each fixed shift. A full period realizes both extrema arbitrarily far out. Centering the interval $[D_h^-,D_h^+]$ gives the unique minimizer. Finally $D_h$ has integral zero over a period, so a constant $D_h$ is zero. \end{proof}

For an additive map $\phi:N\to\mathbb R$ define
\[
\mathcal E_N(\phi)=\sup_{h\in N}\varepsilon(h,\phi(h)).
\]

\begin{theorem}\label{res:4.2}
The inclusion $\iota_N:N\hookrightarrow\mathbb R$ is the unique additive map with finite error. Put $H=\overline{N\bmod1}$ in $\mathbb R/\mathbb Z$. Then its error equals
\begin{equation}\label{eq:2}
\max_{u\in\mathbb R/\mathbb Z}\big(\max_{v\in H} P(u+v)-\min_{v\in H}P(u+v)\big).
\end{equation}
If $H$ is the full circle this equals $\operatorname{osc}P$. Otherwise $H$ consists of the $q$ equally spaced residues $j/q$ for some $q\ge1$ and~\eqref{eq:2} uses only those residues.
\end{theorem}

\begin{proof} Averaging gives $\varepsilon(h,\phi(h))\ge|h-\phi(h)|$. Apply this to all integer multiples of $h$. Thus finite error forces $\phi(h)=h$. Conversely $\mathcal E_N(\iota_N)=\sup_{h\in N}\|D_h\|_\infty\le\operatorname{osc}P$. Continuity allows passage to the closure of the residues. Any two elements of a coset of $H$ differ by an element of $H$, giving~\eqref{eq:2}. The inverse image of $H$ in $\mathbb R$ is a closed subgroup containing $\mathbb Z$. If it has arbitrarily small positive elements it is dense and hence the line. Otherwise its least positive element generates it and divides one. \end{proof}

The order of the supremum and the tail limit can also be handled by requiring \textbf{both endpoints} to be large. For any $\phi$ as above,
\[
\lim_{R\to\infty}\sup_{\substack{h\in N\\t,t+h\ge R}}
|F(t+h)-F(t)-\phi(h)|=\mathcal E_N(\phi).
\]
The left side dominates every fixed-shift limit. The reverse bound follows by adding at most $2\sup_{v\ge R}|G(v)-P(v)|$ to the periodic expression. Restricting only the starting endpoint would allow a negative shift to return to a fixed bounded region.

\section{A sharp positive gap for entire subgroups}\label{sec:5}
\begin{theorem}\label{res:5.1}
Suppose $P$ is nonconstant with least period $p>0$. For integers $q\ge2$ define
\[
d_q=\max_{0\le j<q}\|P(\cdot+jp/q)-P\|_\infty,\qquad
\delta(P)=\inf_{q\ge2}d_q.
\]
Then
\[
0<\delta(P)=\min_{q\ \mathrm{prime}}d_q\le d_2<p/2,\qquad
\operatorname{osc}P<p\le1.
\]
For every subgroup $N$, either $\mathcal E_N(\iota_N)=0$, equivalently $N\subseteq p\mathbb Z$, or $\mathcal E_N(\iota_N)\ge\delta(P)$. Equality in the latter bound occurs.
\end{theorem}

\begin{proof} The period group is closed, proper and contains 1, so the argument of Theorem~\ref{res:4.2} gives $p=1/m$ for some positive integer $m$. Take a maximum point $u$ and a minimum point $v\in(u,u+p)$. Proposition~\ref{res:3.2} gives $P(u)-P(v)<v-u<p$. Also $D_{p/2}(u)>-p/2$ for every $u$ and $D_{p/2}(u+p/2)=-D_{p/2}(u)$. Compactness gives $d_2<p/2$.

Every $d_q$ is positive since $p/q$ is not a period. Put
\[
\omega(r)=\sup_{|s|\le r}\|P(\cdot+s)-P\|_\infty.
\]
Rounding the displacement from a minimum to a maximum to the nearest multiple of $p/q$ gives
\[
\operatorname{osc}P-\omega(p/(2q))\le d_q\le\operatorname{osc}P.
\]
Thus $d_q$ converges to a positive upper bound. If any term is smaller than this limit, all sufficiently late terms exceed that term, so a minimum exists. Otherwise all terms coincide. Grid inclusion gives $d_{q'}\le d_q$ whenever $q'\mid q$ and $q'\ge2$, so a prime attains the minimum.

Repeat the proof of~\eqref{eq:2} with period $p$ in place of 1. The trivial residue group gives zero, a finite residue group of order $q\ge2$ gives $d_q$, and dense residues give $\operatorname{osc}P$. For a minimizing prime $q$, the subgroup $(p/q)\mathbb Z$ has error exactly $\delta(P)$. \end{proof}

Individual shifts close to zero have arbitrarily small error. Requiring the same bound on every multiple produces the positive gap. If $P$ is constant, every subgroup has zero asymptotic inclusion error, while Theorem~\ref{res:2.1} still applies to distinct bases.

\begin{example}\label{res:5.2}
For distinct bases and $0<a\le1/(2\pi)$, Proposition~\ref{res:3.2} and Remark~\ref{res:3.3} realize
\[
P(u)=\alpha+a\sin(2\pi u).
\]
The nonzero constant is forced by normalization but cancels in every increment. The sine difference formula gives
\[
d_q=2a\max_{0\le j<q}|\sin(\pi j/q)|
=\begin{cases}
2a & q\text{ even},\\
2a\cos(\pi/(2q)) & q\text{ odd}.
\end{cases}
\]
The odd values increase with $q$, so $\delta(P)=\sqrt3\,a$ at $q=3$.
\end{example}

\begin{remark}[Sharpness of the factor $1/2$]\label{res:5.3}
Fix $p=1/m$ with $m$ a positive integer and $0<\lambda<1$. On $[0,2p/3]$ set $Q(t)=-\lambda t$, let $Q$ be affine on $[2p/3,p]$ with $Q(p)=0$, and extend it with period $p$. The slopes of $\mathrm{id}+Q$ are $1-\lambda$ and $1+2\lambda$. The maxima of $Q$ occur precisely at $p\mathbb Z$, and $\mathrm{id}+Q$ is strictly increasing. Proposition~\ref{res:3.2} realizes $P=Q+\alpha$. For every $q\ge2$, the grid point $s=p\lceil q/2\rceil/q$ lies in $[p/2,2p/3]$. Hence
\[
d_q\ge |P(s)-P(0)|=\lambda s\ge\lambda p/2.
\]
On $[0,p/6]$ the half-period difference $D_{p/2}$ equals $-\lambda p/2$. On $[p/6,p/2]$ it equals $3\lambda u-\lambda p$ at $u$, ending at $\lambda p/2$. Antisymmetry supplies the other half-period. Consequently
\[
\delta(P)=d_2=\lambda p/2.
\]
For fixed bases and target coordinate, the set of gaps at each admissible least period $p$ is therefore exactly $(0,p/2)$. Proposition~\ref{res:5.5} determines the range when the oscillation is fixed as well.
\end{remark}

\begin{example}[Analytic profiles of small fixed oscillation]\label{res:5.4}
For small oscillations there is no positive uniform lower bound even among real analytic profiles. The coordinates themselves are only required to be continuous. Fix $0<r<1/(2\pi)$ and put
\[
f_\epsilon(t)=\sin(4\pi t)+\epsilon\sin(2\pi t),\qquad
c_\epsilon=\frac{r}{\operatorname{osc} f_\epsilon},\qquad
P_\epsilon=\alpha+c_\epsilon f_\epsilon.
\]
As $\epsilon\downarrow0$, uniform convergence gives $c_\epsilon\to r/2$. Hence $c_\epsilon(4\pi+2\pi\epsilon)<1$ for all sufficiently small positive $\epsilon$. Thus $\mathrm{id}+P_\epsilon$ has positive derivative. Since $f_\epsilon(0)=0$, Proposition~\ref{res:3.2} realizes these profiles with the same target. Each has oscillation $r$. Its nonzero Fourier coefficient at frequency one forces $e^{2\pi i h}=1$ for every period $h$, so the least period is one.

The half-period difference is $-2c_\epsilon\epsilon\sin(2\pi t)$. For $q\ge3$ the residues $2j/q$ modulo one form a grid of order $q/\gcd(q,2)\ge2$. Choose a residue nearest $1/2$, which lies in $[1/3,2/3]$. The modulus of the Fourier coefficient of $D_{j/q}$ at frequency two is bounded by its uniform norm. Thus for $\epsilon<\sqrt3/4$,
\[
d_q\ge \tfrac12 c_\epsilon |e^{4\pi i j/q}-1|
\ge \tfrac{\sqrt3}{2}c_\epsilon>2c_\epsilon\epsilon=d_2.
\]
Consequently $\delta(P_\epsilon)=2c_\epsilon\epsilon$ for all sufficiently small $\epsilon>0$. Since $c_\epsilon\to r/2$, the gap tends to zero as $\epsilon\downarrow0$.

For $p=1/m$ replace $P_\epsilon(t)$ by $\alpha+p(P_\epsilon(t/p)-\alpha)$. This preserves the normalization and scales the least period, oscillation and every $d_q$ by $p$.
\end{example}

\begin{proposition}[Exact range at fixed oscillation]\label{res:5.5}
Fix the bases, the target coordinate, an admissible least period $p=1/m$ and an oscillation $0<r<p$. As the source coordinate varies over those giving these data, the set of possible gaps is
\[
\{\delta(P):P\text{ as above}\}=
\begin{cases}
(0,r] & 0<r<p/2,\\
(r-p/2,p/2) & p/2\le r<p.
\end{cases}
\]
For every value in this set there is a realizing profile with $\delta(P)=d_2(P)$. The minimizing grid need not have order two for other profiles, as Example~\ref{res:5.2} shows.
\end{proposition}

\begin{proof} Put $w=p/2$. Take a maximum point $u$ and a minimum point $v$ of $P$. For each $q\ge2$, choose $v'\in(u,u+p/q]$ congruent to $v$ modulo $p/q$. Strict increase of $\mathrm{id}+P$ gives $P(u)-P(v')<p/q$ and the grid definition gives $P(v')-P(v)\le d_q$. Hence $r<p/q+d_q$. Applying this to a minimizing $q$ from Theorem~\ref{res:5.1} yields $\delta(P)>r-w$. Also $0<\delta(P)<w$ by that theorem and $\delta(P)\le r$ by definition.

Conversely, fix $d$ in the stated range. We construct a continuous $p$-periodic function $Q$ with $Q(0)=0$, unique maximum modulo $p$ at zero, minimum $-r$ and all slopes greater than $-1$. Then $P=\alpha+Q$ is realized by Proposition~\ref{res:3.2}, since $1=mp$, and has least period $p$. In both constructions we ensure
\begin{equation}\label{eq:3}
Q(x)\le-d\quad(w\le x\le 2p/3),\qquad
\|Q(\cdot+w)-Q\|_\infty=d.
\end{equation}
To see why~\eqref{eq:3} suffices, take $x=p\lceil q/2\rceil/q$ for any $q\ge2$. For even $q$ this equals $w$. For odd $q\ge3$ it equals $w+p/(2q)\le 2p/3$. Thus $d_q\ge|Q(x)-Q(0)|\ge d$ for every $q$, while $d_2=d$. This proves $\delta(P)=d_2(P)=d$.

\textbf{Case 1.} Suppose $d\le r/2$. Since $d>r-w$, choose $\max\{r-d,p/6\}<s<w$. Interpolate linearly through
\[
(0,0),\quad(s,d-r),\quad(w,-d),\quad(w+s,-r),\quad(p,0)
\]
and extend periodically. The descending slopes are $-(r-d)/s>-1$. The other slopes are $(r-2d)/(w-s)\ge0$ and $r/(w-s)>0$. The vertices give the required extrema, including when the second segment is horizontal. On $[w,w+s]$ the function decreases from $-d$, and $w+s>2p/3$. The half-period difference equals $-d$ on $[0,s]$ and varies linearly from $-d$ to $d$ on $[s,w]$. Antisymmetry gives~\eqref{eq:3}.

\textbf{Case 2.} Suppose $d>r/2$. Put $\lambda=d/w<1$. Then $w\le r/\lambda<p$ because $d\le r<2d$. Choose $\max\{2p/3,r/\lambda\}<z<p$. Set
\[
Q(t)=-\min\{\lambda t,r\}\quad(0\le t\le z)
\]
and join $(z,-r)$ linearly to $(p,0)$ before extending periodically. The slopes are $-\lambda$, zero and $r/(p-z)$, and $Q$ attains its maximum only at zero modulo $p$. On $[w,2p/3]$ we have $Q\le-d$. For $0\le t\le w$, the slope bound $Q'\ge-\lambda$ on each linear piece gives $Q(t+w)-Q(t)\ge-\lambda w=-d$. Conversely $Q(t+w)\le0$ and $Q(t)=-\lambda t\ge-d$, so the difference is at most $d$. It equals $-d$ at zero. Antisymmetry again gives~\eqref{eq:3}. In particular, when $d=r<w$ the plateau starts at $w$ and the same argument applies. \end{proof}

\begin{remark}[Analytic profiles and the upper endpoint]\label{res:5.6}
A nonconstant real analytic $P$ with least period $p$ and oscillation $r$ cannot attain $\delta(P)=r$. Indeed, equality would force $d_q=r$ for every $q\ge2$. For each prime $q$, a maximum and a minimum would then differ modulo $p$ by a nonzero multiple of $p/q$, of exact order $q$ in $\mathbb R/p\mathbb Z$. This requires infinitely many distinct differences. Yet each extremal level set is finite modulo $p$ by real analyticity and compactness. The restriction here concerns the profile itself.
\end{remark}

\section*{AI use}
OpenAI ChatGPT (GPT-6.3 Astra), including the use of Codex, developed and checked proofs, investigated prior work, drafted and revised the manuscript, and prepared and checked the Markdown, LaTeX and PDF files. Its contributions include the Fourier estimate in Example~\ref{res:5.4} and the direct constructions realizing each gap at order two in Proposition~\ref{res:5.5}.

Anthropic Claude Opus 5.6 reviewed successive drafts, identified the normalization issue in Example~\ref{res:5.2} and proposed the realization argument, the variation of the target coordinate and Example~\ref{res:3.5}. It also suggested the gap bounds and examples in Section~\ref{sec:5}, proposed proofs of the sharp infimum and the full range by interpolation, and supplied the argument in Remark~\ref{res:5.6}.


\begin{thebibliography}{9}\raggedright
\bibitem{Rigidity} E. Kato, \href{https://hexagonmath.org/2612.12050}{Two exponential maps determine the scale of Abel differences}, Hexagon~2612.12050 (2026).
\bibitem{Scales} E. Kato, \href{https://hexagonmath.org/2612.10405}{Scales of exponential Abel transitions: Uniform recovery of the unit and criteria for multiplication}, Hexagon~2612.10405 (2026).
\bibitem{Congruences} E. Kato, \href{https://hexagonmath.org/2701.02421}{Congruences of real exponentiation and Kneser tetration}, Hexagon~2701.02421 (2027).
\bibitem{ChangeBase} E. Kato, \href{https://hexagonmath.org/2612.08229}{Change of base in tetration defines the integers}, Hexagon~2612.08229 (2026).
\bibitem{Phase} J. Justus, A phase law for mixed-base tetration: Logarithmic tails, cocycle structure, and singular asymptotics, Zenodo preprint (2026). \mbox{\href{https://doi.org/10.5281/zenodo.21346803}{doi:10.5281/zenodo.21346803}}.
\bibitem{Circle} J. Justus, The mixed-base tetration phase map is a circle diffeomorphism, Zenodo preprint (2026). \mbox{\href{https://doi.org/10.5281/zenodo.21361967}{doi:10.5281/zenodo.21361967}}.
\bibitem{Walker} P. Walker, Infinitely differentiable generalized logarithmic and exponential functions, Mathematics of Computation 57 (1991), 723--733. \mbox{\href{https://doi.org/10.1090/S0025-5718-1991-1094963-4}{doi:10.1090/S0025-5718-1991-1094963-4}}.
\end{thebibliography}
\end{document}